\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=27mm,top=24mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,needspace}
\usepackage{xcolor}
\definecolor{ink}{HTML}{164E69}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={What Can an Iteration Table Recover? Time, Updates and Arithmetic},pdfauthor={Etsuo Kato},
  pdfkeywords={First-order definability, iteration tables, arithmetic diameter, additive bases, induced structures, successor}}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{example}[theorem]{Example}
\title{\vspace{-2em}\bfseries What Can an Iteration Table Recover?\\[3pt]Time, Updates and Arithmetic}
\author{Etsuo Kato}
\date{2 January 2027}
\begin{document}
\maketitle
\begin{abstract}
An iteration table records a state for each row and time. We study first-order recovery of the clock when time carries only equality. Suppose the rows are translates of one injective sequence and the offsets include zero and at least one positive integer. The parameter-free definable positive shifts are exactly the multiples of the gcd $d$ of the offsets. Order along the residue chains is definable precisely when the offsets divided by $d$ have finite arithmetic diameter, meaning that every integer is a signed sum of uniformly bounded length. For $d=1$, ordinary order is definable if and only if addition is definable. With finitely many parameters, finite arithmetic diameter characterizes recovery of ordinary order and addition for every $d$, as well as recovery of each fixed positive shift not divisible by $d$. When the diameter is finite, the minimum number of parameters for each of successor, order and addition is $d-1$. We describe all induced relations on time using a common row witness and multiplicity predicates, and give examples ranging from successor without order to full arithmetic.

\end{abstract}

\section{Introduction}\label{sec:1}

Suppose that every row lists the successive states of a deterministic process. Can one recognize which column immediately follows a given column? Even injective rows allow arbitrary relabelling of time if the updates are unknown. Overlaps between rows can nevertheless reveal a clock. For example, if the rows are tails of a single injective sequence, the number of omitted states measures each delay. The harder question is whether a single formula can compare arbitrarily distant times.

Let $N=\mathbb N_0$. A table consists of nonempty sorts $A,N,X$ and a relation
\[
R(a,t,x)\quad\Longleftrightarrow\quad T(a,t)=x.
\]
We use functional notation because the graph is total and single-valued. Unless explicitly identified, sorts have no connecting maps beyond $R$. All definitions are first-order and parameter-free unless stated otherwise. Definability in a fixed table allows the formula to depend on the table. The usual enumeration of time is external. Our targets include $S(t)=t+1$, the initial time, the order, arithmetic, and a map taking a visited state to its next state.

Two features of the language matter. A row variable lets a formula ask whether the same row realizes two observations. A common domain lets a formula reuse an output as an input. Related questions for real functions appear in Kato \cite{KatoNamed} on variable bases and separately named graphs and in Kato \cite[Propositions~1 and~16]{KatoRatios} on ratio tables with reusable outputs. The composition test in \S\ref{sec:3} adapts this idea to a faithful action on an arbitrary definable set. We include elementary arithmetic examples to isolate the role of the sorts. For classical definability from multiplication and successor see Robinson \cite[\S{}1]{Robinson}.

Sections~\ref{sec:2}--\ref{sec:4} give general tests for recovering updates and time. Sections~\ref{sec:5}--\ref{sec:6} classify shifts and chain order and eliminate the row and state sorts for translated rows.

Conant~\mbox{\cite[Theorem~D(a)]{Conant}} proves that if $(\mathbb Z,+,0,J)$ for $J\subseteq N$ fails to define order, then every fixed sumset $J+\cdots+J$ has lower asymptotic density zero. Alouf \cite[Proposition~4.2]{Alouf} shows that an expansion of $(\mathbb Z,+,0,1)$ defining a subset of $N$ with bounded gaps in $N$ defines order. In our tables addition itself must be recovered. The exact criterion for chain order is finite arithmetic diameter in the sense of Nathanson \cite{Nathanson}, applied to the normalized offsets. Section~\ref{sec:7} compares the table with the projected observation studied for additive monoids in the paper of Kato \cite{KatoDelays}.

\section{Realization and identifiability}\label{sec:2}

\Needspace{4\baselineskip}
\begin{proposition}[row inversion and realization]\label{res:2.1}
If each $T_a=T(a,-)$ is injective, $R$ defines the partial inverse in the time coordinate. Every such table admits maps $F_a:X\to X$ and seeds $s_a$ satisfying $T(a,n)=F_a^n(s_a)$.
\end{proposition}

\begin{proof}
Existence and uniqueness on the range give the inverse graph by swapping coordinates. Set $s_a=T(a,0)$ and send $T(a,n)$ to $T(a,n+1)$, fixing all other points. Induction proves the claim. This construction uses the external clock.
\end{proof}

\Needspace{4\baselineskip}
\begin{proposition}[relabelling]\label{res:2.2}
For any permutation $\pi$ of time, $T^\pi(a,n)=T(a,\pi(n))$ again has a realization by row-dependent updates when the rows are injective. No single formula defines standard successor throughout this class, even if the seed time is marked.
\end{proposition}

\begin{proof}
Use Proposition~\ref{res:2.1}. The time map $\pi$ with identity maps on the other sorts is an isomorphism from the new table to the old one. Take a transposition of $1$ and $2$ fixing $0$. It does not preserve successor. Isomorphisms preserve formulas by induction on their formation.
\end{proof}

For one fixed structure, an automorphism violating a target excludes definability. Invariance alone need not suffice. For example, the pure order on $N$ is rigid but cannot define doubling, by the interval argument given in \S\ref{sec:7}.

\Needspace{4\baselineskip}
\begin{proposition}[recovering the update]\label{res:2.3}
If $S$ is definable then $0$ is the point outside its image. The table defines the row seeds and the relation
\[
W(a,x,y)\iff \exists t\,\big(T(a,t)=x\land T(a,S(t))=y\big).
\]
It is functional in $x$ per row exactly when repetitions within that row have equal next values. A common update on the visited union exists exactly when
\[
T(a,t)=T(b,u)\ \Longrightarrow\ T(a,t+1)=T(b,u+1)
\]
for all rows and times. Its graph there is $\exists a\,W(a,x,y)$.
\end{proposition}

\begin{proof}
Each condition is precisely independence of the chosen presentation of a visited point. Iterating the resulting map from the recovered seeds reproduces the rows. Outside the visited set, all extensions give identical data.
\end{proof}

If a row index encodes a second input of an operation, $W$ gives that operation only on visited input pairs and with the specified argument convention. There is no general extrapolation to missing inputs.

\Needspace{10\baselineskip}
\section{Composition}\label{sec:3}

\Needspace{4\baselineskip}
\begin{theorem}[faithful action]\label{res:3.1}
Suppose a definable family of total maps $G_t:Y\to Y$ satisfies $G_{m+n}=G_n\circ G_m$, and distinct times give distinct maps. Then addition, order and successor are definable.
\end{theorem}

\begin{proof}
The formula $\forall y\,G_n(G_m(y))=G_k(y)$ identifies $k=m+n$ by faithfulness. Define $m\le k$ by existence of $n$ in this graph, and define successor by $m<k$ with no time strictly between them.
\end{proof}

For example, with $A=X$ one can take $G_t(a)=T(a,t)$. For $T(a,t)=a+t$ on $N$ these hypotheses hold even when time is a separate sort. For $T(a,t)=at$ the same composition instead yields multiplication.

\Needspace{4\baselineskip}
\begin{theorem}[two compositions]\label{res:3.2}
Suppose all three sorts are identified with $N$ and the relation
\[
C(m,n,k)\iff\forall a\ T(T(a,m),n)=T(a,k)
\]
is the graph of a total operation $\star$. Assume the columns separate times and
\[
T(a,m+n)=T(a,m)\star T(a,n)
\]
for all $a,m,n$. Then addition is definable.
\end{theorem}

\begin{proof}
Test $\forall a\, C(T(a,m),T(a,n),T(a,k))$. The identity makes this equality of columns at $m+n$ and $k$, so separation gives the result.
\end{proof}

\Needspace{4\baselineskip}
\begin{example}[one-sorted powers]\label{res:3.3}
We recall the elementary recovery of arithmetic from exponentiation to make the two uses of composition explicit. For $T(a,n)=a^n$ with $0^0=1$, the power-of-a-power law holds including the zero cases. Evaluation at base two distinguishes columns, so $C$ is ordinary multiplication. The second identity is the product law for powers. This recovers both operations with no named base. The externally chosen base two only verifies separation.
\end{example}

\Needspace{4\baselineskip}
\begin{proposition}[standard prime permutation argument]\label{res:3.4}
In the one-sorted multiplication table on $N$, successor is undefinable even with finitely many parameters.
\end{proposition}

\begin{proof}
Choose two primes absent from all positive parameters and exchange their exponents in each positive integer, fixing zero. Unique factorization gives an automorphism fixing the parameters. Any permutation commuting with successor fixes zero and then each integer by induction, a contradiction.
\end{proof}

\Needspace{4\baselineskip}
\begin{proposition}[separate time]\label{res:3.5}
For the power table with $A=X=N$ and a separate copy of $N$ for time, multiplication on time is definable, but successor is not.
\end{proposition}

\begin{proof}
The first composition in Theorem~\ref{res:3.2} still defines multiplication. The second would require using states as times. To see the obstruction, exchange two primes. This induces a multiplicative permutation $\sigma$ of the positive integers, extended by $\sigma(0)=0$ on time. On states fix $0,1$ and write every $a>1$ uniquely as $b^j$ with $j\ge1$ and $b>1$ not a perfect power, by taking the gcd of the prime exponents. Send $b^j$ to $b^{\sigma(j)}$. This bijection intertwines powers with $\sigma$ since $\sigma(jn)=\sigma(j)\sigma(n)$, including the separately checked constant cases at zero. The resulting automorphism moves a time and hence fails to preserve successor.
\end{proof}

\Needspace{10\baselineskip}
\section{Inclusion and persistent collisions}\label{sec:4}

\Needspace{4\baselineskip}
\begin{theorem}\label{res:4.1}
Let $U_t$ be a uniformly definable family of sets of tuples. If $U_t\subsetneq U_{t+1}$ for every $t$, or if all inclusions are strictly reversed, then order and successor are definable.
\end{theorem}

\begin{proof}
In the increasing case $U_s\subseteq U_t$ is a universal formula and is equivalent to $s\le t$ by transitivity and strictness. Reverse the test in the decreasing case. Successor is the covering relation of this order.
\end{proof}

For instance, the column images of $T(a,t)=a+t$ shrink strictly even with three disjoint sorts. Another choice is
\[
K_t=\{(a,b):T(a,t)=T(b,t)\}.
\]
Persistence means
\[
T(a,t)=T(b,t)\ \Longrightarrow\ T(a,t+1)=T(b,t+1).
\]
If collisions persist and a fresh pair collides at each step, these kernels increase strictly. Persistence follows automatically from a common deterministic update. For ${T(a,t)=\max(a-t,0)}$, the pair $(0,t+1)$ witnesses strictness at step $t$, although every column image is all of $N$. The two tests therefore inspect different features.

Strictness cannot simply be dropped. In a table with every entry equal, collisions persist and every permutation of time is an automorphism.

\section{Shifted rows with arbitrary offsets}\label{sec:5}

Return to three disjoint sorts. Assume
\[
T(a,n)=f(n+h_a),\qquad f:N\to X\text{ injective},\qquad
0\in H=\{h_a:a\in A\}\subseteq N.
\]
Assume $H\ne\{0\}$ and let $d$ be its positive gcd. Define $Z(b)$ by requiring the range of row $b$ to contain every row range. Exactly the zero-offset rows satisfy this test since only they reach $f(0)$. Define
\[
L(a,n,m)\iff \exists b\,(Z(b)\land T(a,n)=T(b,m)). \tag{5.1}
\]
Then $L_a$ translates by $h_a$.

\Needspace{4\baselineskip}
\begin{theorem}\label{res:5.1}
A positive constant shift $k$ is parameter-free definable exactly when $d\mid k$.
\end{theorem}

\begin{proof}
For any fixed $h\in H$, characterize its rows by requiring exactly $h$ points outside the image of $L_a$. This uses a fixed finite list of distinct witnesses exhausting that complement. Existentially selecting such a row defines the shift by $h$. Some finite subset of $H$ has gcd $d$, since successive gcds can decrease only finitely often. By Bézout write $d=p-q$ with $p,q$ nonnegative sums of chosen offsets, permitting empty sums. Fixed compositions define both shifts. The equation $x+p=y+q$ recovers $y=x+d$ without applying a partial inverse outside its domain. Finite iteration gives every positive multiple of $d$.

Conversely act on time by $r+di\mapsto\rho(r)+di$ for a permutation of the residues. Conjugate by $f$ on its image, fixing unused states and all rows. This preserves every entry. If $d\nmid k$, exchanging residues zero and $k\bmod d$ violates the shift at zero.
\end{proof}

Write
\begin{gather}
D_\ell=\left\{\sum_{i=1}^{\ell}(h_i-h'_i):h_i,h'_i\in H\right\}, \tag{5.2} \\
x\preceq_d y\iff y-x\in dN,\qquad
Q(x,y,u,v)\iff y-x=v-u\in dN. \tag{5.3}
\end{gather}
Zero permits padding. The increasing sets $D_\ell$ are symmetric, satisfy $D_i+D_j=D_{i+j}$ and exhaust $d\mathbb Z$ by Bézout. A subset of $d\mathbb Z$ is syndetic there if every block of some fixed number of consecutive lattice points meets it.

For $\widehat H=\{h/d:h\in H,\ h>0\}$, let the length of an integer be the least number of terms from $\widehat H\cup(-\widehat H)$ summing to it. The supremum of these lengths is the arithmetic diameter of $\widehat H$ \cite[Theorem~2 and \S{}3]{Nathanson}. If $D_\ell=d\mathbb Z$, the diameter is at most $2\ell$. Conversely a diameter bound $m$ gives $D_m=d\mathbb Z$ by grouping positive and negative terms and padding with zeros. The next theorem identifies what this metric condition means for the observation language.

\Needspace{4\baselineskip}
\begin{theorem}[bounded differences]\label{res:5.2}
The following conditions are equivalent.

\begin{enumerate}
\setlength{\itemsep}{0pt}
\item $D_\ell=d\mathbb Z$ for some $\ell$.
\item Some $D_\ell$ is syndetic in $d\mathbb Z$.
\item $Q$ is definable.
\item The chain order $\preceq_d$ is definable.
\item The chain order is definable with finitely many parameters from any of the three sorts.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Bounded gaps ($1\Leftrightarrow2$).} Condition 1 implies 2. Under 2 there is a fixed $K$ such that each $n\in d\mathbb Z$ has $n+r\cdot d\in D_\ell$ for some $0\le r\le K$. All these finitely many corrections $r\cdot d$ belong to a common $D_j$. Subtraction gives $n\in D_{\ell+j}$.

\textbf{Recovery ($1\Rightarrow3\Rightarrow4\Rightarrow5$).} Assume 1. Quantify two lists of $\ell$ rows and let $\Phi,\Psi$ denote the corresponding compositions of the maps $L_a$. Require
\[
\Phi(x)=\Psi(y),\qquad \Phi(u)=\Psi(v),\qquad
\forall z\,\exists w\ \Phi(z)=\Psi(w).
\]
For translation amounts $p,q$ the first two tests give $y-x=v-u=p-q$. The last test says $p\ge q$, as seen by taking $z=0$ externally and, conversely, setting $w=z+p-q$. Thus no initial time needs to be named. Condition 1 supplies witnesses for every allowed difference. This proves 3, which gives 4 by $Q(x,y,x,y)$, and 4 implies 5.

\textbf{Coset interchange ($5\Rightarrow2$).} Suppose condition 2 fails. Expand the table for the proof by an ordered integer group with its usual unit, identifying time with its nonnegative cone, and by $f$ and the offset map. In an elementary extension, indicated by stars, we seek $c<c'$ in $dN^*$ such that for every standard $\ell\ge1$,
\[
[c,c']\cap D_\ell^*=\varnothing,\qquad c'-c\notin D_\ell^* .
\]
These requirements are finitely satisfiable. It suffices to consider the largest index $\ell$ involved, since the sets increase. The nonsyndetic set $D_\ell$ is proper and symmetric and contains zero, so some positive $e\in dN$ lies outside it. Arbitrarily long empty lattice blocks exist. Each lies on one side of zero, and reflection puts it on the positive side. Choose endpoints $c,c+e$ inside one such block. Compactness applied to the elementary diagram gives the extension.

The external union $G=\bigcup_{\ell\ge1}D_\ell^*$ over standard indices is a subgroup of $d\mathbb Z^*$ containing every extended offset and every standard multiple of $d$. The cosets $c+G,c'+G$ are disjoint. For $g\in G$,
\[
c+g\ge0\quad\Longleftrightarrow\quad c'+g\ge0,
\]
since otherwise $-g\in[c,c']$. Interchange $c+g$ and $c'+g$ whenever nonnegative, fixing all remaining times. This involution $\sigma$ commutes with translation by every extended offset because adding an element of $G$ preserves each coset and the displacement on each coset is constant. Explicitly, for $n=c+g\ge0$ and an extended offset $h$,
\[
\sigma(n+h)=c'+g+h=\sigma(n)+h.
\]
The other exchanged coset gives the reverse calculation, and elsewhere both times are fixed.

Fix every row, act by $f^*\sigma(f^*)^{-1}$ on visited states and fix unused states. This gives an automorphism of the table reduct. It fixes every standard time. Indeed, any standard time in the exchanged cosets would be a standard multiple of $d$, hence in $G$, whereas neither coset meets $G$. All original states are therefore fixed as well, since each originally visited state has a standard preimage and unused states remain unused by elementarity. Yet $c\preceq_d c'$ and $c'\not\preceq_d c$. A definition with original parameters would still define the expanded chain relation in the extension by elementarity, contradicting this automorphism.
\end{proof}

\Needspace{4\baselineskip}
\begin{corollary}[without parameters]\label{res:5.3}
Ordinary order and addition are each parameter-free definable exactly when $D_\ell=\mathbb Z$ for some $\ell$.
\end{corollary}

\begin{proof}
Addition defines order by existence of an addend. Ordinary order defines successor, forcing $d=1$ by Theorem~\ref{res:5.1}. Then ordinary order is chain order, so Theorem~\ref{res:5.2} gives the required bound. Conversely $1\in D_\ell$ forces $d=1$, and Theorem~\ref{res:5.2} gives order, hence zero, and the addition graph $Q(0,u,x,y)$.
\end{proof}

\Needspace{4\baselineskip}
\begin{theorem}[with parameters]\label{res:5.4}
Allow finitely many parameters from any of the table sorts.

\textbf{(a)} The following are equivalent.

\begin{enumerate}
\setlength{\itemsep}{0pt}
\item $D_\ell=d\mathbb Z$ for some $\ell$.
\item Ordinary order is definable.
\item Ordinary addition is definable.
\end{enumerate}

\textbf{(b)} For each fixed $k>0$ with $d\nmid k$, definability of $x\mapsto x+k$ is also equivalent to these conditions. Shifts by multiples of $d$ are always definable without parameters. In particular, for $d>1$ the criterion applies to successor, whereas for $d=1$ successor is always available.

\textbf{(c)} Under condition 1 the minimum number of parameters for each of ordinary successor, order and addition is $d-1$. Time parameters alone attain this minimum.
\end{theorem}

For monoid offsets, Kato established the minimum for successor and addition in \mbox{\cite[Theorem~6.1]{KatoDelays}}. We adapt its chain argument using the relation $Q$ from Theorem~\ref{res:5.2}.

\begin{proof}
Under condition 1, $Q$ and $\preceq_d$ are parameter-free definable. Name the $d-1$ times $0,\ldots,d-2$, using no parameters for $d=1$. The minimal elements of $\preceq_d$ are precisely the chain origins $0,\ldots,d-1$. The remaining origin $d-1$ is the unique minimal element distinct from all the named ones. The shift by $d$ defines $d$ from zero. For $0\le r<d$, the formula $Q(r,x,r+1,y)$ tests that $x$ lies on the chain of $r$ and $y=x+1$, using $d$ as the third argument in the last case. Their finite disjunction defines successor $S$. Now addition is given by
\[
\bigvee_{r=0}^{d-1}\exists w\,\bigl(Q(r,x,y,w)\land z=S^r(w)\bigr).
\]
Indeed the unique applicable chain gives $w=y+x-r$. This proves 3, hence 2, and iteration gives every fixed positive shift.

If condition 1 fails, the automorphism in the proof of Theorem~\ref{res:5.2} fixes all original parameters and reverses $c<c'$, excluding ordinary order. Moreover both exchanged cosets lie in $d\mathbb Z^*$. For $d\nmid k$ the time $c+k$ is fixed, whereas $\sigma(c)+k=c'+k\ne c+k$. Elementarity therefore excludes a definition of this shift as well.

For the lower bound in (c), a time parameter marks its own chain and a visited state $f(n)$ marks the chain of $n$. With fewer than $d-1$ such parameters, at least two chains are unmarked. Interchanging these chains as in Theorem~\ref{res:5.1} fixes every parameter, including all rows and unused states. Its action on time is nontrivial, so it cannot preserve successor, since any permutation preserving successor fixes zero and then every time. Order defines successor and addition defines order, so the same lower bound holds for all three targets. For $d=1$ the lower bound is automatic.
\end{proof}

\Needspace{4\baselineskip}
\begin{corollary}[density test]\label{res:5.5}
The conditions of Theorem~\ref{res:5.2} hold exactly when some $D_j$ has positive upper Banach density in $\mathbb Z$. In particular, positive upper Banach density of $H$ suffices.
\end{corollary}

\begin{proof}
Write $d^*(B)=\limsup_{m\to\infty}\sup_{t\in\mathbb Z}|B\cap[t,t+m)|/m$. The forward implication follows from $d^*(d\mathbb Z)=1/d$. Conversely let $B=D_j$ have $d^*(B)=\delta>0$. We give the packing proof of the difference-set theorem stated by Révész \cite[Proposition~3]{Revesz}, who attributes it to Furstenberg \cite[Proposition~3.19(a)]{Furstenberg}. Any finite family of $k$ disjoint translates of $B$ satisfies $k\delta\le1$, since along intervals approaching $\delta$ each fixed translation changes the count by at most twice the absolute displacement. Since $B=D_j\subseteq d\mathbb Z$ is nonempty, start with the translate by zero and add disjoint translates with translation vectors in $d\mathbb Z$ until maximal. The bound forces termination with a finite nonempty set $F\subseteq d\mathbb Z$ of vectors. Every translate by $t\in d\mathbb Z$ meets one of these translates, so
\[
d\mathbb Z=F+(B-B)=F+D_{2j}.
\]
This gives bounded gaps in the lattice, hence condition 2. Finally $H\subseteq D_1$.
\end{proof}

\Needspace{4\baselineskip}
\begin{example}[splitting digits]\label{res:5.6}
If $H$ consists of numbers with binary digits supported entirely on even positions or entirely on odd positions, splitting the digits gives $D_2=\mathbb Z$, although $1,2\in H$ and $3\notin H$.
\end{example}

\Needspace{4\baselineskip}
\begin{example}[successor without order]\label{res:5.7}
For finite $H$ each $D_\ell$ is finite. Thus $H=\{0,1\}$ recovers successor without order. The same holds for the infinite set ${H=\{0\}\cup\{2^i:i\in N\}}$. Infinite arithmetic diameter here is a special case of Nathanson \cite[Theorem~3]{Nathanson} on integers supported on finitely many primes. Bell et al. \cite[\S{}3]{Bell} study lengths for powers of a fixed base. A short count suffices here. Modulo $2^m$ each summand has only $m+1$ possible residues, including zero. Hence $D_\ell$ occupies at most $(m+1)^{2\ell}$ residues, fewer than $2^m$ for sufficiently large $m$ at fixed $\ell$. Theorem~\ref{res:5.2} applies regardless of row multiplicities.
\end{example}

\Needspace{10\baselineskip}
\section{All induced relations on time}\label{sec:6}

For arbitrary $H$ as in \S\ref{sec:5}, put
\begin{gather}
E(x,y,u,v)\iff \exists a\,(L(a,x,y)\land L(a,u,v)), \tag{6.1} \\
P_j(x,y)\iff |\{a:L(a,x,y)\}|\ge j\quad(j\ge1). \tag{6.2}
\end{gather}
Thus $E$ tests equality of differences realized by a single row, and $P_1(x,y)$ is $E(x,y,x,y)$.

\Needspace{4\baselineskip}
\begin{theorem}[elimination of rows and states]\label{res:6.1}
The parameter-free relations on time definable in the table are exactly those definable in $(N,E,(P_j)_{j\ge1})$. Under the equivalent conditions of Theorem~\ref{res:5.2} one may replace $E$ by $Q$. If also $d=1$, the resulting structure is interdefinable with $(N,+,(H_j)_{j\ge1})$, where $H_j$ consists of offsets occurring at least $j$ times.
\end{theorem}

\begin{proof}
The table defines $E$ and each $P_j$ by counting distinct row witnesses for the latter. For the converse, the zero-offset rows all define the same bijection $f$ from time onto the visited states. Split state quantifiers into visited and unused cases. Represent visited states by their unique times and translate evaluation by $L$. Unused states meet only equality tests. Track their equality classes, allowing a fresh class precisely when the fixed unused set has more elements than the current number of classes. Each such cardinality test has a fixed truth value in this table.

For each assigned row choose a pair encoding its offset, so that $L(a,x,y)$ holds for that row. Such a pair can start at any time and satisfies $P_1(x,y)$. Two such pairs represent the same offset precisely when $E$ holds between them. Keep a separate equality partition of the assigned row variables, since distinct rows can have the same offset. An atom $L(a,s,t)$ becomes $E(x_a,y_a,s,t)$. For an existential row quantifier, either reuse an existing row class or choose a pair for a fresh class. Split into the finitely many possibilities for which existing classes have this offset, testing agreement and disagreement by $E$. If exactly $j$ classes agree, require $P_{j+1}$ on the new pair. This is necessary and sufficient for an unused row of that offset. These translations preserve truth for each represented assignment, so induction through Boolean operations and quantifiers handles arbitrary nesting.

Under the equivalent conditions of Theorem~\ref{res:5.2}, $Q$ is available and $E(x,y,u,v)$ is equivalent to $Q(x,y,u,v)\land P_1(x,y)$. For $d=1$, addition defines $Q$ by a common addend, and the reverse follows from Corollary~\ref{res:5.3}. Finally $H_j(t)$ is $P_j(0,t)$ and $P_j(x,y)$ says $x+t=y$ for some $t\in H_j$.
\end{proof}

\Needspace{4\baselineskip}
\begin{corollary}[monoid offsets]\label{res:6.2}
If $H$ is a nontrivial additive submonoid, the induced relations are those of $(N,Q,(P_j)_{j\ge1})$. With one row per offset, $Q$ alone suffices.
\end{corollary}

\begin{proof}
Closure gives $D_1=H-H=d\mathbb Z$. The monoid $M=H/d$ is cofinite. Indeed, modulo any positive $p\in M$ its residues form a submonoid of a finite group, hence a subgroup, and gcd one makes this subgroup full. Choose one representative in $M$ per residue and add multiples of $p$. Thus $P_1$ removes from $\preceq_d$ only finitely many shifts $i\cdot d$ for $i\notin M$. These shifts are fixed iterates of the chain cover relation. With unique rows all higher predicates are empty.
\end{proof}

\Needspace{4\baselineskip}
\begin{example}[squares]\label{res:6.3}
With $H=N$, doubling the rows at offsets in $B\subseteq N$ and keeping one elsewhere gives precisely $(N,+,B)$. The same information can sometimes be encoded with unique rows. Let $B$ be the squares including zero and take $H=B$ with one row per offset. Every positive odd number is $(k+1)^2-k^2$ and every positive even number is a sum of two positive odd numbers. Thus $D_2=\mathbb Z$ and Theorem~\ref{res:6.1} again gives $(N,+,B)$.

For historical context, Point \cite[\S{}1]{Point} attributes undecidability of addition with a square predicate to Putnam. We recall the elementary definition of multiplication to identify exactly what the table recovers. For consecutive squares $s<t$ the equation $t=s+2n+1$ identifies $s=n^2$, since the gap after $k^2$ is $2k+1$. Order and one are definable from addition, so the square function is definable. Now $(x+y)^2=x^2+y^2+2z$ defines $z=xy$. Thus outside the monoid case even a single row per offset can encode full arithmetic.
\end{example}

\Needspace{10\baselineskip}
\section{Projection and the remaining question}\label{sec:7}

Projection gives only
\[
\Delta(x,y)\iff\exists a\,L(a,x,y)\iff y-x\in H.
\]
For a nontrivial additive monoid $H$, Kato \cite[Theorem~1.1]{KatoDelays} proves that $\Delta$ and $\preceq_d$ are interdefinable. In the full table the minimum number of parameters for successor and addition is then $d-1$, while after projection no finite set of parameters recovers addition \mbox{\cite[Theorem~6.1]{KatoDelays}}.

For arbitrary offsets as in \S\ref{sec:5}, the projection $\Delta$ is definable in the full table. Hence if $\Delta$ defines $\preceq_d$, even with finitely many parameters, Theorem~\ref{res:5.2} implies $D_\ell=d\mathbb Z$ for some $\ell$. Kato \cite[Theorem~9.2]{KatoDelays} gives a quantitative refinement for the projection by bounding the stage at which the difference set is syndetic in terms of the quantifier rank of the defining formula. For the full table, Theorem~\ref{res:5.2} also proves sufficiency of the bounded-difference condition. Theorem~\ref{res:5.4} extends the parameter count to every offset set of finite normalized arithmetic diameter, and Theorem~\ref{res:6.1} describes the induced structure even when the diameter is infinite. With unique rows and monoid offsets this structure is interdefinable with $Q$ by Corollary~\ref{res:6.2}.

We prove the strict loss under projection directly, using only the easy direction of the comparison with chain order. By cofiniteness of $H/d$, $\Delta$ is definable from $\preceq_d$ by deleting finitely many fixed chain shifts. For $H=N$ the projection is exactly ordinary order.

\Needspace{4\baselineskip}
\begin{proposition}\label{res:7.1}
Pure order on $N$ does not define doubling.
\end{proposition}

\begin{proof}
Compare the marked tuples $(x,2x)$ and $(x,2x+1)$ with $x>2^q$. With $r$ moves remaining in the Ehrenfeucht--Fraïssé game, preserve the order of the marked points and require corresponding finite gaps, counted in unmarked points and including the initial gap, to be equal or both at least $2^r-1$. The final rays are both infinite. These conditions hold initially. Repeat a matched point when it is selected again. In equal gaps or final rays copy the position from the left. In unequal large gaps put $b=2^{r-1}-1$. Each gap has at least $2b+1$ points. Copy any side of size less than $b$ exactly, leaving at least $b$ on the other side, or leave at least $b$ on both sides if neither is small. This maintains the conditions for $r-1$ moves. At zero moves all atomic formulas agree. Induction on formulas, using the response to match existential witnesses in either direction, gives agreement through quantifier rank $q$. The tuples disagree on doubling for every such choice of $x$.
\end{proof}

\Needspace{4\baselineskip}
\begin{corollary}\label{res:7.2}
For every nontrivial additive monoid $H$, the projected relation $\Delta$ cannot define $Q$, even with finitely many parameters.
\end{corollary}

\begin{proof}
Since $\Delta$ is definable from $\preceq_d$, it suffices to exclude a definition of $Q$ from $\preceq_d$ with finitely many parameters. In the pure chain order, identify times externally with pairs $(r,i)$ representing $r+d\cdot i$, $0\le r<d$. Split each quantifier into a finite disjunction over chain labels for existential quantifiers and a conjunction for universal ones. Comparisons within a chain become comparisons of indices, and both order comparisons and equalities across distinct chains are false. Every fixed parameter index is definable in pure order by counting predecessors. A definition of $Q$ would therefore define doubling in pure order by evaluating $Q(0,d\cdot i,d\cdot i,d\cdot j)$ on chain zero, which holds exactly when $j=2i$, contradicting Proposition~\ref{res:7.1}.
\end{proof}

The classification uses exact translates on the entire time domain. What replaces the multiplicity predicates when rows are translates only after row-dependent initial segments? Rows with the same eventual offset may then disagree at early times, so the fresh-row test in Theorem~\ref{res:6.1} would have to account for those observations.

\clearpage
\begingroup
\small
\pdfbookmark[1]{References}{references}

\endgroup

\pdfbookmark[1]{AI assistance}{ai-assistance}
\section*{AI assistance}

ChatGPT (GPT-6.3 Astra), including the use of Codex, was used throughout the initial research, proof development and verification, literature review, drafting and revision. Codex was used to edit the manuscript, prepare the \LaTeX{} source, compile the PDF and check both files for consistency.

Claude Opus 5.6 reviewed four drafts and subsequently checked the formatting and consistency of the Markdown, \LaTeX{} and PDF files. It proposed the bounded-difference criterion, the coset interchange argument, the extension beyond monoid offsets and the classification with finitely many parameters. Its further suggestions included the extension of the sharp parameter count to offsets of finite normalized arithmetic diameter, a density test and the comparison with projected monoid delays. Gemini 3.1 Pro provided AI reviews of the first two drafts and suggested clarifications and references.

ChatGPT (GPT-6.3 Astra) was used to verify these proposals, develop the elimination argument using $E$ for arbitrary offsets, and prove the density equivalence and the strict loss of definability under projection.
\end{document}